\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,needspace}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\allowdisplaybreaks[1]
\theoremstyle{remark}

\numberwithin{equation}{section}

\usepackage{esint,bm,mathrsfs}

\title[Aperture Thresholds for Gaussian Heat Square Functions]{Aperture Thresholds for Gaussian Heat Square Functions}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\hypersetup{pdftitle={Aperture Thresholds for Gaussian Heat Square Functions},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}

\begin{document}
\begin{abstract}
For $1<p<2$ the square function with squared integrand $e^{\lambda t\Delta}|\nabla e^{t\Delta}f|^2$ has dimension-independent $L^p$ bounds exactly for $0\le\lambda<(p-1)/(2-p)$. At equality its norm grows at least as $d^{1/4}$ and above equality at least exponentially in $d$. For $2\le p<\infty$ the bounds are uniform in both dimension and aperture.
\end{abstract}
\maketitle

\section{Introduction}
A heat square function can average the gradient over a second diffusion before integrating in time. Although the averaging preserves its total squared mass, it can increase the $L^p$ norm below two. We ask how much diffusion is possible uniformly over Euclidean dimensions. For related questions about the dependence on $p$ in Littlewood--Paley theory see \cite{Xu}.

Two different estimates give the same restriction. A Gaussian conditional expectation controls the maximal function associated with the square, while a differential inequality supplies the energy bound. To see why equality fails, we integrate the output on a radial region whose width varies with the dimension.

\section{Normalization and theorem}

For \(P_t=e^{t\Delta}\) on \(\mathbb R^d\) with heat kernel \((4\pi t)^{-d/2}e^{-|x|^2/(4t)}\), fix \(\lambda\ge0\) and use the \emph{probability-normalized Gaussian-averaged horizontal gradient} square
\[
 S_\lambda f(x)
 =\left(\int_0^\infty P_{\lambda t}|\nabla P_t f|^2(x)\,dt\right)^{1/2}. \tag{1}
\]
For \(\lambda=0\), \(P_0\) is the identity. The parameter $\lambda$ specifies a second heat evolution at time $\lambda t$.

\textbf{Theorem 2.1.} For fixed \(1<p<2\), the \(L^p(\mathbb R^d)\) operator norm of (1) is bounded uniformly over $d$ if and only if
\[
 0\le\lambda<\lambda_*(p)=\frac{p-1}{2-p}. \tag{2}
\]
At the equality aperture, for all sufficiently large $d$,
\(\|S_{\lambda_*}\|_{p\to p}\ge c_p d^{1/4}\). For \(\lambda>\lambda_*\) the norm has an exponential lower bound \(\|S_\lambda\|_{p\to p}\ge c_{p,\lambda}e^{c'_{p,\lambda} d}\) for sufficiently large $d$. Both lower bounds follow from the Gaussian $f_d(x)=e^{-|x|^2/2}$.

For $2\le p<\infty$ the bounds are uniform in $d$ and $\lambda\ge0$. At $p=2$ the norm is $1/\sqrt2$.

For the subcritical range in (2), choose $p_0$ and set $r,q,\eta$ by
\[
 1+\frac{\lambda}{1+\lambda}<p_0<p,\qquad r=p/p_0,\qquad q=p/2,\qquad
 \eta=p[(p-1)-\lambda(2-p)].
\]
An explicit upper bound is
\[
 \|S_\lambda f\|_p\le (r/(r-1))^{(1-q)/p_0}\eta^{-1/2}\|f\|_p.
\]
We begin with Schwartz inputs and extend the bounds by approximation.

\section{Gaussian comparison and dimension-free heat maximal inequality}

Gaussian hypercontractivity \cite{N,G} (for the standard Gaussian Ornstein--Uhlenbeck operator \(T_\rho\), \(\|T_\rho h\|_2\le\|h\|_{p_0}\) if \(1<p_0\le2,\rho^2\le p_0-1\)) gives the pointwise inequality
\[
 P_{\lambda t}|P_t f|^2(x)\le
 \big(P_{(1+\lambda)t}|f|^{p_0}(x)\big)^{2/p_0}
 \qquad\text{if } \lambda/(1+\lambda)\le p_0-1. \tag{3}
\]
Indeed take independent standard normal vectors $Z$,$W$ and put \(h(z)=f(x+\sqrt{2(1+\lambda)t}\,z)\) and \(\rho=\sqrt{\lambda/(1+\lambda)}\). The left side is \(\|T_\rho h\|_{L^2(d\gamma)}^2\), and the right side is \(\|h\|_{L^{p_0}(d\gamma)}^2\). For complex $f$ use \(|T_\rho h|\le T_\rho|h|\); for \(\lambda=0\) this is Jensen. For the underlying logarithmic Sobolev inequality see \cite{G}.

We also need the dimension-free heat maximal estimate \cite{S}, \(M_Hg=\sup_{t>0}P_t|g|\), \(\|M_Hg\|_r\le r/(r-1)\|g\|_r\) for \(r>1\). Here is a direct reversible-Brownian proof to fix the constant and the actual measure. For a finite time set \(0=t_0<t_1<\cdots<t_m\), use the heat Brownian path \(X_t=X_0+\sqrt2 W_t\) under the sigma-finite stationary path measure \(dX_0\,d\mathbb P\). Its law at each $t$ is Lebesgue measure and its transition density is symmetric. Conditioning on \(X_{t_i},\ldots,X_{t_m}\), the conditional mean of \(g(X_0)\) is \(P_{t_i}g(X_{t_i})\), as follows by integrating the symmetric transition kernels (equivalently reverse martingale conditional expectation). Its conditional mean on \(X_0=x\) is \(P_{2t_i}g(x)\). For \(g\ge0\), conditional Jensen therefore bounds the maximal heat norm over these times by the reverse martingale maximal \(L^r\) norm, at most \(r/(r-1)\|g(X_0)\|_r=r/(r-1)\|g\|_r\). The finite-time Doob proof works on this sigma-finite measure: for a nonnegative martingale with terminal $g$ in \(L^r\), decompose the first crossing of a level $t$ along the increasing reversed filtration, obtaining
\[
 t\mu\{\max M>t\}\le\int_{\{\max M>t\}} g\,d\mu.
\]
Each crossing set has finite measure. Indeed, contractivity of conditional expectation and Markov's inequality yield
\[
 \mu\{\max_{0\le i\le m} M_{t_i}>t\}
 \le\sum_{i=0}^m \mu\{M_{t_i}>t\}
 \le(m+1)t^{-r}\|g\|_r^r<\infty .
\]
Write $M^*=\max_i M_{t_i}$. Its $r$th power is integrable since it is dominated by the sum of the $r$th powers of this finite family. Multiplying the crossing estimate by $rt^{r-2}$, integrating and using Tonelli gives
\[
\begin{aligned}
 \|M^*\|_r^r
 &\le r\int g(X_0)\int_0^{M^*}t^{r-2}\,dt\,d\mu\\
 &=\frac r{r-1}\int g(X_0)(M^*)^{r-1}\,d\mu
 \le\frac r{r-1}\|g\|_r\|M^*\|_r^{r-1}.
\end{aligned}
\]
Division gives the stated constant when the norm is positive. For the original finite set of heat times run the preceding argument at their halves to compensate for $P_{t_i}P_{t_i}=P_{2t_i}$. Let the finite sets exhaust positive rational times; heat continuity extends the supremum to all $t$. This proof gives the exact scale 2 in the Rota identity without affecting the final all-time maximal operator.

\section{Subcaloric energy with the exact aperture coefficient}

For Schwartz $f$ define
\[
 F(x,t)=P_{\lambda t}|P_t f|^2(x),\quad Q(x,t)=P_{\lambda t}|\nabla P_t f|^2(x),\quad A=1+\lambda .
\]
Commutation of the heat semigroup with derivatives and the identity \(\Delta |u|^2=2\operatorname{Re}(\bar u\Delta u)+2|\nabla u|^2\) give
\[
 (A\Delta-\partial_t)F=2Q,\qquad |\nabla F|^2\le4FQ. \tag{4}
\]
Indeed put $u=P_t f$. Differentiating both occurrences of time gives
\[
 \partial_tF=\lambda\Delta F+2P_{\lambda t}\operatorname{Re}(\bar u\Delta u),
 \qquad \nabla F=2P_{\lambda t}\operatorname{Re}(\bar u\nabla u).
\]
Subtracting the first identity from $A\Delta F$ leaves precisely the gradient square in the product rule. The second identity gives
$|\nabla F|\le2(P_{\lambda t}|u|^2)^{1/2}(P_{\lambda t}|\nabla u|^2)^{1/2}$ by Cauchy--Schwarz in the heat probability kernel. At $\lambda=0$ the same calculation uses point evaluation.

Fix \(1<p<2\), \(q=p/2\in(1/2,1)\), and \(\epsilon>0\). Write \(F_\epsilon=F+\epsilon\), \(U_\epsilon=F_\epsilon^q-\epsilon^q\). Chain rule and (4) yield
\[
 \begin{split}
 (A\Delta-\partial_t) U_\epsilon
 &=2q F_\epsilon^{q-1} Q+Aq(q-1)F_\epsilon^{q-2}|\nabla F|^2\\
 &\ge 2q[1-2A(1-q)]F_\epsilon^{q-1}Q
 =\eta\,F_\epsilon^{q-1}Q,\qquad
 \eta=p[(p-1)-\lambda(2-p)].
 \end{split}\tag{5}
\]
The inequality direction uses \(q-1<0\) and \(|\nabla F|^2\le4F_\epsilon Q\). The coefficient is strictly positive exactly in (2).

Integrate (5) on \(0\le t\le T\) and over all $x$. For fixed \(T,\epsilon\), Schwartz decay uniformly on the finite time interval and the regularization ensure that \(U_\epsilon\) and its relevant derivatives are integrable; the Laplacian's total integral vanishes (or insert compact cutoffs and let their radii tend to infinity). Thus the left side is the initial integral minus the terminal integral. The latter is nonnegative, and \((|f|^2+\epsilon)^q-\epsilon^q\le |f|^{2q}\) by concavity. Letting $T\to \infty $ and \(\epsilon\downarrow0\) by monotone convergence gives
\[
 \int_{\mathbb R^d}\int_0^\infty F^{q-1}Q\,dt\,dx\le \eta^{-1}\|f\|_p^p. \tag{6}
\]
Set the integrand at \(F=Q=0\) to zero and at \(F=0<Q\) to infinity (the latter set is null by (6)). This treats zeros when \(\lambda=0\) as well, without assuming positivity.

Now choose \(p_0\) as in the theorem and \(F^*(x)=\sup_{t>0}F(x,t)\). Equations (3) and the heat maximal inequality give
\[
 \int(F^*)^q\le\int(M_H|f|^{p_0})^{p/p_0}
 \le (r/(r-1))^r\|f\|_p^p.
\]
Pointwise almost everywhere, extracting the sup factor gives
\[
 (S_\lambda f)^p=(\int Q\,dt)^q
 \le (F^*)^{q(1-q)}(\int F^{q-1}Q\,dt)^q.
\]
H\"older in $x$ with exponents \(1/(1-q),1/q\), followed by (6), proves
\[
 \|S_\lambda f\|_p^p
 \le (r/(r-1))^{r(1-q)}\eta^{-q}\|f\|_p^p .
\]
Taking $p$-th roots gives the stated constant since $r/p=1/p_0$ and $q/p=1/2$. Both the choice $p_0<p$ and positivity of $\eta$ require precisely the strict inequality in (2).

\section{Gaussian lower bounds}

Use \(f_d(x)=e^{-|x|^2/2}\), and put \(u=1+2t,\ v=1+(2+4\lambda)t=1+ct,\ R=|x|^2\). Heat Gaussian convolution gives
\[
 P_t f_d=u^{-d/2}e^{-R/(2u)},\qquad
 |\nabla P_t f_d(y)|^2=u^{-d-2}|y|^2e^{-|y|^2/u}.
\]
Completing the square in the second Gaussian convolution (conditionally the translated Gaussian has mean \((u/v)x\) and coordinate variance \(2\lambda t\,u/v\)) yields the exact identity
\[
 \frac{Q(x,t)}{f_d(x)^2}=
 \exp\!\left[-\frac d2(\log u+\log v)+R(1-1/v)\right]
 \left(\frac R{v^2}+\frac{2d\lambda t}{uv}\right). \tag{7}
\]

The probability density \(f_d^p/\|f_d\|_p^p\) is centered Gaussian with covariance \(I_d/p\). Under it \(R\) has mean \(d/p\) and variance \(2d/p^2\). Thus the shell
\[
 \mathcal E_d=\{|R-d/p|\le(4/p)\sqrt d\}
\]
has probability at least \(7/8\) by Chebyshev, and for large $d$ its points satisfy \(d/(2p)\le R\le 2d/p\).

At equality \(\lambda=(p-1)/(2-p)\), \(c=2p/(2-p)\), hence \(c(1/p-1/2)=1\). Denote by \(E(t,R)\) the exponent in (7). It satisfies \(E(0,R)=0\) and
\[
 E'(0,R)=c(R-d/p),\qquad
 E''(t,R)=\frac d2(4/u^2+c^2/v^2)-2c^2R/v^3.
\]
On the shell and \(0\le t\le d^{-1/2}\), the first derivative at zero is bounded in magnitude by \(C_p\sqrt d\), and the second derivative throughout this interval by \(C_p d\). Taylor with integral remainder therefore proves \(E(t,R)\ge-C_p\), uniformly on the whole shell and interval. The bracket in (7) is at least \(R/v^2\ge c_p d\). Consequently
\[
 S_{\lambda_*} f_d(x)^2/f_d(x)^2
 \ge \int_0^{d^{-1/2}} c_p d\,dt=c_p\sqrt d
 \quad(x\in\mathcal E_d).
\]
Integrate the $p$-th power using the shell's fixed probability to get \(\|S_{\lambda_*}f_d\|_p/\|f_d\|_p\ge c'_p d^{1/4}\).

For \(\lambda>\lambda_*\), put \(E(t,R)=dL(t)+(R-d/p)(1-1/v)\), where
\[
 L(t)=-\tfrac12(\log(1+2t)+\log(1+ct))+\tfrac1p(1-1/(1+ct)).
\]
Then \(L(0)=0,\ L'(0)=c(1/p-1/2)-1>0\). By differentiability there is a fixed interval \(0<t_0<t_1\) and a positive constant \(\alpha\), depending only on $p$,$\lambda $, such that \(L(t)\ge\alpha\) on it. On \(\mathcal E_d\) and that interval, \(E(t,R)\ge \alpha d-C_p\sqrt d\ge\alpha d/2\) for sufficiently large $d$, and the bracket in (7) is at least \(c_{p,\lambda}d\). Integrating the fixed-length interval and then the shell gives the exponential lower bound. Thus at equality the norm grows at least as $d^{1/4}$, and at each larger aperture it grows at least exponentially.

\section{The remaining exponents}

At $p=2$, stationarity and the basic heat energy identity \(\frac{d}{dt}\|P_t f\|_2^2=-2\|\nabla P_t f\|_2^2\), together with \(P_t f\to0\) in \(L^2\) as \(t\to\infty\), give \(\|S_\lambda f\|_2^2=\frac12\|f\|_2^2\) for every \(\lambda\ge0\).

For $p>2$ we recall the stochastic proof of the vertical square function estimate. In the stationary Brownian path measure of Section 3 on $[0,T]$, the reversed process \(Y_s=X_{T-s}\) is again heat Brownian (condition on \(Y_0\) with Lebesgue measure; this follows from the symmetric transitions). Itô's formula applied to \(M_s=P_{T-s}f(Y_s)\) shows that the time derivative cancels the diffusion generator, so this is a martingale with quadratic variation \(2\int_0^T|\nabla P_t f(X_t)|^2dt\). The usual scalar/Euclidean Burkholder--Davis--Gundy inequality conditional on the initial reversed point, then integrated in that point, bounds the \(p/2\)-moment of the square variation by \(C_p\|f\|_p^p\), since its endpoints are \(P_T f\) and $f$, and the heat semigroup is an \(L^p\) contraction. For $p\ge 2$, conditional Jensen on the original \(X_0=x\) bounds the \(L^p\) norm of \(S_1\) truncated at $T$ by this martingale square estimate. Let $T\to \infty $. The ordinary vertical \(S_0\) then satisfies
\[
 |\nabla P_t f|^2\le P_{t/2}|\nabla P_{t/2}f|^2,\qquad
 S_0 f\le\sqrt2 S_1 f,
\]
by spatial Jensen and a change of time.

Finally let \(q=p/2>1\) and \(g\ge0\) have \(L^{q'}\) norm one. Self-adjointness of heat and Tonelli give
\[
 \int(S_\lambda f)^2 g
 =\int_0^\infty\int |\nabla P_t f|^2 P_{\lambda t}g
 \le\int (S_0f)^2 M_Hg
 \le q\,\|S_0 f\|_p^2.
\]
The last step uses $\|M_H g\|_{q'}\le q'/(q'-1)\|g\|_{q'}=q$. For $\lambda=0$ the vertical estimate applies directly. This gives a strong upper bound uniform in both $d$ and $\lambda$ for every fixed $p>2$.

For all asserted upper ranges, extension from Schwartz $f$ to general \(L^p\) is legitimate: approximate in \(L^p\), and at each fixed $t>0$ the heat gradient kernel is in \(L^{p'}\), giving pointwise (even uniform in $x$ for that $t$) convergence of gradients. Fatou in (1) and then in $x$ yields the asserted bound for the actual square of the limiting $f$; the Hilbert norm triangle inequality also shows the usual sublinear continuity. For the critical and supercritical lower ranges already Schwartz examples suffice.\qed

\Needspace{12\baselineskip}
\section*{Lean formalization}
Lean 4 source files associated with this paper are available in the
\href{https://github.com/alizeisnotalice/PTZ-Lean/tree/main/Papers/aperture-thresholds-for-gaussian-heat-square-functions}{PTZ Lean repository}. The files include auxiliary results and results stated under explicit hypotheses. Their coverage of the theorems in this paper has not been independently verified, and a complete formal verification of the paper is not claimed.

\section*{Declaration of AI use}
The authors used OpenAI Codex for mathematical reasoning, proof development, literature searches, drafting, revision and \LaTeX{} typesetting. In particular, Codex assisted with the reverse martingale inequality and the aperture-dependent energy bound. The authors take full responsibility for the content of this paper.

\end{document}